\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Clique and chromatic numbers of zero-divisor graphs of matrix rings over finite fields},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}

\newcommand{\qb}[1]{[#1]}
\newcommand{\Lg}{\mathcal L}

\title{Clique and chromatic numbers of zero-divisor graphs\\ of matrix rings over finite fields}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $\Gamma$ be the zero-divisor graph of the matrix ring $M_n(\F_q)$. We show that its clique number has order $q^{\lfloor n^2/4\rfloor}$ for every fixed $n$, and that for $n=2k+1\ge3$ its chromatic number is at least of order $q^{k^2+k+1/2}$. Consequently, for every odd $n\ge3$ the ratio of the chromatic number to the clique number is unbounded as $q$ grows. The lower bound rests on a variance estimate for the inclusion graph of $k$- and $(k+1)$-subspaces of $\F_q^{2k+1}$; the upper bound on a counting lemma for families of flags that form a tournament under inclusion. The results are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
For a ring $A$ let $\Gamma(A)$ be the graph whose vertices are the nonzero zero divisors of $A$, two distinct vertices $x,y$ being adjacent if $xy=0$ or $yx=0$, and let $\chi$ and $\omega$ be its chromatic and clique numbers. Beck~\cite{beck} conjectured that $\chi=\omega$ for commutative rings, which is not true in general. Zero-divisor graphs of matrix rings were studied, in directed form, by Akbari and Mohammadian~\cite{am}; \DJ uri\'c, Jev\dj eni\'c and Stopar~\cite{djs} considered compressed zero-divisor graphs of $M_n(\F_q)$ and asked for the clique number of the undirected compressed one. Recently Asensio, Garc\'\i a-Marco and Knauer~\cite{agk} proved that $\chi$ is bounded by a function of $\omega$ for all rings, and that no such function can be polynomial, already for finite commutative rings. For $M_2(\F_q)$ one has $\chi/\omega\to1$~\cite{m2}, while for $M_3(\F_q)$ the ratio $\chi/\omega$ is unbounded~\cite{m3}. Here we treat all $n$.

The lower bound for $\omega$ in Theorem~\ref{clique} is not new: block matrices of the kind used by Akbari and Mohammadian~\cite[Theorem~8]{am} for the directed graph give $\omega\ge q^{\lfloor n^2/4\rfloor}$ for $n\ge2$, as recorded in~\cite[Lemma~2.5]{agk}. The new part of Theorem~\ref{clique} is the matching upper bound, where adjacency only requires one of the two products to vanish.

Throughout, $\Gamma=\Gamma(M_n(\F_q))$, $\qb m=1+q+\dots+q^{m-1}$, and
\[c_n=(n+1)\big(2(n+2)2^{n+1}+2^{n+1}+1\big).\]

\begin{theorem}\label{clique}
For all $n\ge1$ and all prime powers $q$,
\[q^{\lfloor n^2/4\rfloor}-1\ \le\ \omega(\Gamma)\ \le\ c_n\,q^{\lfloor n^2/4\rfloor}.\]
\end{theorem}

\begin{theorem}\label{chrom}
For $n=2k+1\ge3$,
\[\chi(\Gamma)\ \ge\ \frac{\qb{k+1}^2\,|\mathrm{GL}_k(\F_q)|}{1+\sqrt q\,\qb k}.\]
\end{theorem}

The right-hand side is of order $q^{k^2+k+1/2}$, and $\lfloor n^2/4\rfloor=k^2+k$.

\begin{corollary}\label{ratio}
Let $n=2k+1\ge3$ and let $C\ge0$ be an integer. If $q>(3\cdot2^kC\,c_n)^2$, then $\chi(\Gamma)>C\,\omega(\Gamma)$.
\end{corollary}

We have not tried to optimise the constants.

\section{Subspaces}
Let $V=\F_q^n$ and let $\Lg_j$ be the set of its $j$-dimensional subspaces. We use that an $a$-dimensional space has at most $2^bq^{b(a-b)}$ subspaces of dimension $b$ $(0\le b\le a)$.

\begin{lemma}\label{var}
Let $0\le j\le n/2$ and let $g\colon\Lg_j\to\mathbb R$ have sum zero. Then
\[\sum_{Z\in\Lg_{j+1}}\Big(\sum_{U\in\Lg_j,\,U\subset Z}g(U)\Big)^2\le\beta_j\sum_{U\in\Lg_j}g(U)^2,\qquad\beta_j=\sum_{i=1}^{j}\big(\qb{n-i}-\qb i\big).\]
\end{lemma}
\begin{proof}
Induction on $j$; for $j=0$ the sum zero condition says $g=0$. Let $j\ge1$. For $U,U'\in\Lg_j$ the number of $Z\in\Lg_{j+1}$ containing $U+U'$ equals the number of $Y\in\Lg_{j-1}$ contained in $U\cap U'$ if $U\ne U'$ (both are $1$ or $0$, according as $\dim(U+U')=j+1$ or not), and for $U=U'$ the two numbers are $\qb{n-j}$ and $\qb j$. Expanding the squares therefore gives
\[\sum_{Z\in\Lg_{j+1}}\Big(\sum_{U\subset Z}g(U)\Big)^2=\sum_{Y\in\Lg_{j-1}}h(Y)^2+\big(\qb{n-j}-\qb j\big)\sum_Ug(U)^2,\qquad h(Y)=\sum_{U\supset Y}g(U).\]
Now $\sum_Yh(Y)=\qb j\sum_Ug(U)=0$, and $\sum_Yh(Y)^2=\sum_Ug(U)\sum_{Y\subset U}h(Y)$. By the Cauchy--Schwarz inequality and induction,
\[\Big(\sum_Yh^2\Big)^2\le\sum_Ug^2\,\sum_U\Big(\sum_{Y\subset U}h(Y)\Big)^2\le\beta_{j-1}\sum_Ug^2\,\sum_Yh^2,\]
so $\sum_Yh^2\le\beta_{j-1}\sum_Ug^2$.
\end{proof}

\begin{lemma}\label{match}
Let $n=2k+1$ and let $(U_i,K_i)$, $1\le i\le m$, be pairs with $U_i\in\Lg_k$ and $K_i\in\Lg_{k+1}$ such that $U_i\subset K_j$ if and only if $i=j$. Then $m\,\qb{k+1}\le(1+\sqrt q\,\qb k)\,|\Lg_k|$.
\end{lemma}
\begin{proof}
We may assume $m\ge1$. The $U_i$ are distinct, and so are the $K_i$. Put $N=|\Lg_k|$ and let $g$ be the indicator function of $\{U_1,\dots,U_m\}$ minus $m/N$. Then $g$ has sum zero, $\sum g^2\le m$, and since each $K_i$ contains $\qb{k+1}$ members of $\Lg_k$, of which only $U_i$ is among the $U_j$, the sum of $g$ over the subspaces of $K_i$ is $1-\mu$, where $\mu=m\qb{k+1}/N$. Lemma~\ref{var} gives $m(1-\mu)^2\le\beta_km$. Finally
\[\beta_k=\sum_{i=k+1}^{2k}\qb i-\sum_{i=1}^{k}\qb i=\sum_{i=1}^{k}\big(\qb{k+i}-\qb i\big)=\sum_{i=1}^kq^i\,\qb k=q\,\qb k^2.\qedhere\]
\end{proof}

\section{The chromatic number}
\begin{proof}[Proof of Theorem~\ref{chrom}]
Let $S$ be the set of matrices $x$ of rank $k$ with $x^2=0$; they are vertices of $\Gamma$. For $x\in S$ the image $U_x\in\Lg_k$ lies in the kernel $K_x\in\Lg_{k+1}$, and each pair $U\subset K$ arises from exactly $|\mathrm{GL}_k(\F_q)|$ matrices. Hence $|S|=|\Lg_k|\,\qb{k+1}\,|\mathrm{GL}_k(\F_q)|$. Let $I\subset S$ be independent. For distinct $x,y\in I$ we have $xy\ne0$, that is, $U_y\not\subset K_x$. Hence the pairs $(U_x,K_x)$, $x\in I$, are distinct and satisfy the hypothesis of Lemma~\ref{match}, so $|I|\le(1+\sqrt q\,\qb k)|\Lg_k|/\qb{k+1}$. Apply this to the colour classes inside $S$.
\end{proof}

\section{The clique number}
For the lower bound in Theorem~\ref{clique} take, as in~\cite{am,agk}, the matrices with a nonzero block of size $\lfloor n/2\rfloor\times\lceil n/2\rceil$ in the upper right corner and zeros elsewhere; the product of any two of them is zero.

The upper bound comes from the following lemma. Let $r,s\ge0$ and $\dim V=2r+s$.

\begin{lemma}\label{tour}
Let $\mathcal S$ be a set of pairs $(U,K)$ with $U\subset K$, $\dim U=r$, $\dim K=r+s$, such that any two distinct members $(U,K),(U',K')$ satisfy $U'\subset K$ or $U\subset K'$. Then $|\mathcal S|\le2(r+1)\,2^{r+s+1}q^{rs+\lfloor s^2/4\rfloor}$.
\end{lemma}
\begin{proof}
Let $x(U)=\#\{K:(U,K)\in\mathcal S\}$, and for $d\ge0$ let $B(d)=2^{s-d}q^{(s-d)r}$ if $d\le s$ and $B(d)=0$ otherwise. At most $B(d)$ spaces of dimension $r+s$ contain a given space of dimension $r+d$, and $B$ is non-increasing. Let $U\ne U'$ and $\dim(U+U')=r+d$. Every pair of members with first entries $U$ and $U'$ has $U'\subset K$, so that $U+U'\subset K$, or $U\subset K'$. Hence
\[x(U)\,x(U')\le B(d)\,\big(x(U')+x(U)\big).\]
It follows that if $d\ge1$ and $x(U),x(U')>2B(d)$, then $\dim(U+U')<r+d$, that is,
\[\dim(U\cap U')\ge r-d+1.\qquad(\ast)\]
Next, every ordered pair of members $p=(U,K)$, $p'=(U',K')$ satisfies $U'\subset K$ or $U\subset K'$, and the two conditions are exchanged by swapping $p$ and $p'$. Counting, there is a member $(U_0,K)\in\mathcal S$ such that at least half of the members $(U',K')$ have $U'\subset K$. So it suffices to bound $\sum x(U)$ over the $r$-subspaces $U$ of this $K$.

Give $U$ the level $i\in\{0,\dots,r\}$, the least $i$ such that $i=r$ or $x(U)>2B(i+1)$. Then $x(U)\le2B(i)$ (for $i=0$ because $x(U)\le B(0)$). Let $A_i$ be the set of $U\subset K$ of level $i$ with $x(U)>0$; it is empty if $i>s$. For $i\le s$ and $U,U'\in A_i$ we have $\dim(U\cap U')\ge r-i$: this is clear if $i=r$, and follows from $(\ast)$ with $d=i+1$ if $i<r$. So, if $A_i\ne\emptyset$, fix $U_1\in A_i$; every $U\in A_i$ contains a subspace $P\subset U_1$ of dimension $r-i$. There are at most $2^{r-i}q^{(r-i)i}$ such $P$, and at most $2^iq^{is}$ spaces $U$ with $P\subset U\subset K$ and $\dim U=r$. Therefore
\[\sum_{U\in A_i}x(U)\le2^{r}q^{(r-i)i+is}\cdot2B(i)\le2^{r+s+1}q^{rs+i(s-i)},\]
and $i(s-i)\le\lfloor s^2/4\rfloor$. Sum over the $r+1$ levels.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{clique}]
Let $T$ be a clique. Since $xy=0$ implies $\operatorname{rank}x+\operatorname{rank}y\le n$, at most one member of $T$ has rank greater than $n/2$. Fix $r\le n/2$, put $s=n-2r$, and note that $\lfloor n^2/4\rfloor=r^2+rs+\lfloor s^2/4\rfloor$.

\emph{Members of rank $r$ with $x^2=0$.} Their pairs (image, kernel) satisfy the hypothesis of Lemma~\ref{tour}, and at most $q^{r^2}$ matrices share a pair. So there are at most $2(r+1)2^{r+s+1}q^{r^2+rs+\lfloor s^2/4\rfloor}\le2(n+2)2^{n+1}q^{\lfloor n^2/4\rfloor}$ of them.

\emph{Members of rank $r$ with $x^2\ne0$.} Distinct such members have distinct images: if $\operatorname{im}x=\operatorname{im}y$ and $xy=0$ then $\operatorname{im}x=\operatorname{im}y\subset\ker x$. They also have distinct kernels: if $\ker x=\ker y$ and $xy=0$ then $\operatorname{im}y\subset\ker x=\ker y$. Fix one such member $x_0$, if any. Each other one, $y$, has $\operatorname{im}y\subset\ker x_0$ or $\operatorname{im}x_0\subset\ker y$. The first alternative allows at most $2^rq^{rs}$ images and the second at most $2^sq^{rs}$ kernels. As $rs\le\lfloor n^2/4\rfloor$, there are at most $(2^{n+1}+1)q^{\lfloor n^2/4\rfloor}$ such members.

Summing over the at most $n$ values of $r$ and adding the possible member of large rank gives $|T|\le c_nq^{\lfloor n^2/4\rfloor}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{ratio}]
We have $|\mathrm{GL}_k(\F_q)|\ge2^{-k}q^{k^2}$, $\qb{k+1}\ge q^k$ and $1+\sqrt q\,\qb k\le3q^{k-1/2}$. By Theorem~\ref{chrom}, $\chi\ge q^{k^2+k+1/2}/(3\cdot2^k)$. By Theorem~\ref{clique}, $C\omega\le C\,c_n\,q^{k^2+k}$.
\end{proof}

\begin{remark}
For $n=3$ the corollary is weaker in its constants than~\cite{m3}, where the exact clique number $2q^2-q+2$ is used. We do not know the order of $\chi$ for $n\ge4$, nor whether $\chi/\omega$ is bounded for even $n\ge4$.
\end{remark}

\section{Formal verification}
Theorems~\ref{clique} and~\ref{chrom} and Corollary~\ref{ratio} are verified in Lean~4 (v4.36.0, Mathlib v4.36.0), in the repository and at the commit
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
\texttt{a4c3b481bda7042e5d120d1fb64fc7b6576b4f97}
\end{center}
The theorems are
\begin{center}
\texttt{le\_cliqueNum},\quad\texttt{cliqueNum\_le},\quad\texttt{mul\_cliqueNum\_lt\_chromaticNumber}\\
in \texttt{Proofs/ZdgMnClique.lean}, and \texttt{le\_chromaticNumber} in \texttt{Proofs/ZdgMnOdd.lean}.
\end{center}
Only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} are used.

\section*{Acknowledgments}
This note was primarily generated with Claude and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}